\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,microtype,iftex}
\ifPDFTeX\usepackage[T1]{fontenc}\fi
\usepackage{lmodern}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Forty-Eight-Clock Glitch- and Transition-Robust Hardware Masking of Ascon-p[12] for Orders One through Five with Zero Online Randomness},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Fixed-location simulation and structural costs for the NIST SP 800-232 permutation}}
\makeatletter
\renewcommand{\@cite}[2]{\textup{[\kern.2pt#1\if@tempswa , #2\fi\kern.2pt]}}
\ifXeTeX\newsavebox{\TightLinkBox}
\newcommand{\TightLinkTarget}[2]{%
  \leavevmode\begingroup
  \sbox{\TightLinkBox}{#2}%
  \kern-.25pt%
  \kern.25pt\usebox{\TightLinkBox}\endgroup}
\renewcommand{\hyper@link}[3]{%
  \begingroup\Hy@pstringdef\Hy@testname{\HyperDestNameFilter{#2}}%
  \TightLinkTarget{/S /GoTo /D (\Hy@testname)}{#3}\endgroup}
\renewcommand{\hyper@linkurl}[2]{%
  \begingroup\Hy@pstringdef\Hy@pstringURI{#2}%
  \TightLinkTarget{/S /URI /URI (\Hy@pstringURI)}{#1}\endgroup}
\fi\makeatother
\newcommand{\ascon}{\mbox{Ascon-p[12]}}
\newcommand{\bit}{\mathbb F_2}
\newcommand{\ind}[1]{[#1]}
\newcommand{\ror}{\operatorname{ROR}}
\newcommand{\GE}{\mathrm{GE}}
\newcommand{\third}{\ensuremath{\,\tfrac{1}{3}}}
\newcommand{\twothirds}{\ensuremath{\,\tfrac{2}{3}}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\title{Forty-Eight-Clock Glitch- and Transition-Robust Hardware Masking of Ascon-p[12] for Orders One through Five with Zero Online Randomness}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02; expanded 2027-01-03; revised 2027-01-04}
\begin{document}
\begingroup
\let\LARGE\huge
\maketitle
\endgroup

\begin{abstract}
Our earlier serialized implementation of \ascon{} needed no fresh randomness
during the rounds but took 252 clocks per call. The new circuit likewise
draws all its randomness at input capture. On that edge it registers the
first linear rows masked with a fresh uniform private seed. At full width
the on-core generator derives one tile of nonlinear masks per round from
the seed, and the registered output shares are ready 48 clock intervals
after capture at every order from one through five.

A fixed probe inside the generator sees a sequence: uniformity in each
round does not determine its joint distribution. We prove strong
non-interference for arbitrary fixed input shares by simulating the joint
history of one twelve-round call, including combinational predecessors and
register transitions. The order bounds the total number of fixed internal bit
locations and requested output shares.

At third order the setup grows from 1,986 to 6,222 bits. Halving the
generator width saves 10,060\third{} gate equivalents in the unbuffered
pre-layout inventory but adds twelve clocks. On the full-width first-order
netlist, no univariate PROLEAD statistic reached the threshold. CocoAlma's
formal verdict covers only cycles 0--4.
\end{abstract}

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
& & \multicolumn{3}{c}{$K=320$ (48 clocks)} & $K=160$ & $K=18$ \\
\cmidrule(lr){3-5}\cmidrule(lr){6-6}\cmidrule(l){7-7}
$d$ & Setup bits & XOR2 & Flip-flops & GE & GE (60 clocks) & GE (252 clocks) \\
\midrule
1 & 725    & 8,435   & 4,588  & 64,774\third      & 63,733           & 62,183 \\
2 & 3,199  & 23,819  & 9,977  & 154,268\third     & 150,167\third    & 141,339\third \\
3 & 6,222  & 44,072  & 16,459 & 265,544\third     & 255,484          & 236,400 \\
4 & 13,394 & 78,067  & 27,697 & 458,595\twothirds & 442,270\twothirds & 409,044\twothirds \\
5 & 20,155 & 118,442 & 39,090 & 665,643           & 637,937          & 582,255 \\
\bottomrule
\end{tabular*}
\caption{Width, area and latency for \ascon. The nonlinear mask generator
supplies $K$ coordinates per tile. Setup is per call at every width; online
entropy is zero. GE counts are exact pre-P\&R unbuffered structural cell
inventories in Nangate45 NAND2 units, including register controls. They
are not timing-closed ASIC areas.}
\label{tab:front}
\end{table}

\paragraph{Comparison at third order.}
Relative to our earlier design for orders one through three~\cite{previous},
the full-width circuit cuts the interval count by a factor of $5.25$.
With the same cell expansion, the inventory falls by 5.14\% and
$\GE\cdot\text{clocks}$ by 81.93\%. Elapsed time also depends on the
input setup path and clock period.

\newpage
\section{The permutation as a masked interface}\label{sec:contract}

We implement the twelve-round permutation of NIST SP 800-232 on two to
six Boolean shares. The parallel first-order design of Gro\ss{} and
Mangard uses domain-oriented masking (DOM) and draws 320 random bits
per active cycle (Section~7.3). Our core
instead takes a fresh private seed with the shares and generates the masks
on chip.
This changes what a probe can see. The same gate serves twelve rounds,
and two mask sequences can be correlated even if each round in isolation
has the right distribution. We keep each data gate at a fixed row and bit
position and tile only the nonlinear mask generator. A fixed probe then
depends on a bounded set of data coordinates, while its mask sequence
can be treated as one random variable.

\paragraph{Inputs and randomness.}
Let $1\le d\le5$, $n=d+1$ and $X_i\in\bit^{320}$ for $0\le i<n$.
The input tuple is arbitrary and fixed; its decoded value is
$x_0=\sum_i X_i$, with addition by XOR. On each call the core receives
an independent uniform private setup string of the length in
Table~\ref{tab:front}. It acquires no independent bits after capture.
Input sharing and the external entropy source are outside the core.
The internal mask generator, its storage and the output bank are inside.
Setup strings must not be reused.

\paragraph{What a location reveals.}
One internal observation selects one physical bit location, fixed for the
entire invocation. We disclose its combinational predecessors back to
register outputs or primary pins, including both arms of every multiplexer,
at every step. This includes disabled logic and the successive Boolean
values that determine glitches and old-to-new transitions in this model.
For a flip-flop (FF) update we disclose old Q and the full D cone,
including feedback, enable and synchronous clear. A Q-only observation
stops at Q. Clock, reset, mode, control and enables are public.
An external output request for index $i$ gives the history of all 320
registered output bits of share $i$; the D logic remains internal.
The budget counts distinct locations globally, not afresh in each round.

\paragraph{Legal calls and quantifiers.}
The theorem concerns one twelve-round call (\texttt{p8}=0). Clear all
registers on a synchronous reset edge. Release reset and assert \texttt{start}
only at edge zero, with stable shares and fresh setup. Then hold the input
pins at zero. With $B=\lceil320/K\rceil$, \texttt{valid} pulses for one
edge at $12(B+3)$; the outputs hold until reset. Reset before the next
call. For each public configuration and choice of locations and outputs,
the same index set and simulator must work for every fixed input tuple.

\begin{theorem}[Whole-invocation simulation]\label{thm:main}
For $K\in\{320,160,80,40,18\}$ and every setup, the XOR of the final
outputs equals the NIST \ascon{} permutation~\cite{nist} on $x_0$.
For uniform setup the output tuple is uniform among all sharings of this
value. Given $p$ internal locations and a set $O$ of output indices with
$p+|O|\le d$, there is a location-dependent set $\mathcal I$ with
$|\mathcal I|\le p$ and a simulator using only $(X_i)_{i\in\mathcal I}$
that samples the exact joint view, including the requested outputs.
\end{theorem}

This is fixed-input strong non-interference (SNI)~\cite{sni}. Allowing the simulator
the indices $\mathcal I\cup O$ gives the probe-isolating non-interference
(PINI) index condition of Cassiers and Standaert~\cite{pini,compress}:
at most $p$ indices beyond $O$. With uniformly shared input, any such
projection is independent of the secret. We do not assume this input law
in the theorem. The distinction between a robust observation model and
composability matters~\cite{robust}: the theorem concerns the permutation,
not each reduction in isolation. It does not cover mobile probes, a bus
for the price of a bit, analog timing, coupling or metastability.

\section{A round in four intervals}\label{sec:round}
\subsection{Native round and register cuts}

Each stage registers its masked rows before reducing them. To locate
these registers in the native round, write $g=64w+b$ for bit $b$ of
word $w$, least significant bit first.
For rounds $h=0,\ldots,11$ the bytes $c_h$ in hexadecimal are
\[
\mathtt{f0\ e1\ d2\ c3\ b4\ a5\ 96\ 87\ 78\ 69\ 5a\ 4b}.
\]
On words $z=(z_0,\ldots,z_4)$ define
\begin{align*}
 L_c(z)&=(z_0+z_4,z_1,z_2+z_1+c,z_3,z_4+z_3),\\
 \chi(u)_w&=u_w+(1+u_{w+1})u_{w+2},\\
 T(v)&=(v_0+v_4,v_1+v_0,\neg v_2,v_3+v_2,v_4),\\
 D_w(z_w)&=z_w+\ror_{\rho_w}(z_w)+\ror_{\sigma_w}(z_w).
\end{align*}
Here $c$ enters the low byte of word two, $1$ denotes an all-ones word,
products are bitwise, and word indices in $\chi$ are cyclic modulo five.
The rotation pairs $(\rho_w,\sigma_w)$ are $(19,28),(61,39),(1,6),
(10,17),(7,41)$. Applying $D$ wordwise gives the round $DT\chi L_{c_h}$.

There are two stages $S\in\{L,N\}$ with $m_L=n$ and $m_N=n^2$ physical
rows. At each round and coordinate let $V^S_r$ be a data contribution,
$Q^S_r$ its mask and $A^S_t$ a direct mask for $0\le t<d$. We require
$\sum_{r<m_S}Q^S_r=\sum_{t<d}A^S_t$. Parenthesized superscripts identify
the stage of each register array:
\begin{equation}\label{eq:cuts}
 H^{(S)}_r=V^S_r+Q^S_r,\qquad U^{(S)}_t=A^S_t\ (t<d),\qquad
 U^{(S)}_d=\sum_{r<m_S}H^{(S)}_r .
\end{equation}
The direct slots load alongside the rows. The last slot loads only
\emph{after} the row registers. Its predecessor cone contains a column of
registered values at a single coordinate, never unregistered products.

\subsection{Assigning the products to rows}
The input mux selects $Z_r=X_r$ on the first edge and the feedback
$Z_r=D(U^{(N)}_r)$ from the preceding round thereafter. This combinational
choice gives $V^L_r=L_{\ind{r=0}c_h}(Z_r)$, where brackets denote indicators
broadcast as needed. Nonlinear row $r=in+j$, $0\le i,j<n$, draws one
slot per word:
\[
 \lambda(r)=(i,j,i,j,(i+j)\bmod n),\qquad u_w=U^{(L)}_{\lambda_w(r),w}.
\]
The row computes
\[
 v_w=(u_{w+1}+\ind{\lambda_{w+1}(r)=0})u_{w+2}+\ell_w u_w,
 \qquad \ell_w=\begin{cases}\ind{i=0}&w=1,3,\\
                            \ind{j=0}&w=0,2,4.\end{cases}
\]
The contribution is $V^N_r=T(v)$ with the inversion in $T$ only at $r=0$. The circuit
shares the operand complements of slot zero and fixes the linear
inclusions at elaboration. Diffusion acts on registered $U^{(N)}$ slots.
The isolated bank $Y_i$ takes $D(U^{(N)}_i)$ only on the final edge.

\paragraph{Decoding.}
Adjacent selectors enumerate all ordered pairs at each product position:
$(i,j)$ and $(j,i)$ do so directly, $(j,i+j)$ and $(i+j,i)$ by subtraction
modulo $n$, even for composite $n$. Each product of decoded sums thus
expands once. Complementing slot zero complements the decoded operand.
Each linear term uses every slot once (word four along $j=0$), and each
affine constant enters once.

Let $W^L_h=L_{c_h}(x_h)$ and $W^N_h=T\chi(W^L_h)$. The parity condition
in~\eqref{eq:cuts} now gives the following identities by induction over the rounds:
\begin{equation}\label{eq:decode}
\begin{aligned}
 \sum_r V^S_r&=W^S_h, &
 U^{(S)}_d(h,g)&=W^S_h[g]+\sum_{t<d}A^S_t(h,g),\\
 \sum_i D(U^{(N)}_i)&=x_{h+1}.&&
\end{aligned}
\end{equation}
The first $Z$ decodes to $x_0$. The last equality supplies the next
round's input. The identity for $U^{(S)}_d$ describes a captured value;
it does not justify deleting wires from a glitch cone.

\subsection{Schedule and interface timing}\label{sec:schedule}
Only the nonlinear mask source needs $B=\lceil320/K\rceil$ tile loads.
Its $K$ offsets serve
$g=jK+i<320$ on tile $j$ for $0\le i<K$. Both the linear source and the
data rows retain their full width. Table~\ref{tab:timing} gives the edge
numbers relative to $h(B+3)$. At full width a single load supplies all
320 coordinates, leaving four intervals between successive linear captures.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Offset & $K=320$ & Registers loaded \\
\midrule
$0$ & 0 & $H^{(L)}$ and $U^{(L)}_{t<d}$; capture setup on the first edge only \\
$1$ & 1 & $U^{(L)}_d$; initialize nonlinear working coefficients if $B>1$ \\
$2+j$ & 2 & Tile $j$ of $H^{(N)},U^{(N)}_{t<d}$; advance if another tile remains \\
$B+2$ & 3 & All of $U^{(N)}_d$ \\
$B+3$ & 4 & Next linear capture, or $Y$ and \texttt{valid} on the final edge \\
\bottomrule
\end{tabular*}
\caption{A round with $0\le j<B$. The last edge and the first edge of the
next round coincide. No extra edge is needed to drain the circuit.}
\label{tab:timing}
\end{table}

The old nonlinear slots may be overwritten tile by tile because $H^{(L)}$
has already captured the feedback. The linear slots stay fixed during
all product loads. The feedback mux can still toggle. The controller uses
a one-hot phase of length $B+3$, a twelve-bit one-hot round register and a
valid FF. It decodes the next round's byte from the next one-hot value,
including at start. The interval count is $12(B+3)$.

An active-high synchronous \texttt{rst} edge clears every FF. At edge
zero, \texttt{start} is high and \texttt{x}, \texttt{seed} and the public
mode \texttt{p8} must already be stable: the first linear computation lies
on the input setup path. The pins then stay at zero. The output holds
from the \texttt{valid} pulse until the mandatory reset before reuse.
With \texttt{p8}=0 and $K=320$, capture and completion are edges 0 and 48.
These are 49 active edges excluding reset, with no serial preparation
inside the core.

\section{A mask source for complete time vectors}\label{sec:source}

Since a probe stays in place, we group the values at one position in
round order into a single symbol. Most symbols have twelve bits. The
direct nonlinear masks use eleven-bit symbols and a separate terminal bit.
Finite fields specify \emph{constant binary columns}. For a column $v$
and an array $a$ of symbols, $\langle a,v\rangle$ is the XOR of the symbols
selected by the ones of $v$. The circuit does not multiply secret field elements.

\subsection{Columns that survive partial disclosure}
For $q=7,9$ we use the polynomial basis of $\mathbb F_{2^q}$ modulo
$z^7+z+1$ and $z^9+z^4+1$, respectively. The verifier checks that the powers
of $\alpha_q$, the residue of $z$, visit every nonzero field element exactly
once before returning to one.

At label $x=\alpha_q^i$, the binary column $C_q(k,i)$ concatenates the
coefficient vectors of the following powers, low coefficient first within
each vector:
\[
 x,x^3,\ldots,x^{2\lfloor k/2\rfloor-1},
 \qquad\text{followed by a single 1 if $k$ is odd.}
\]
Its length is $l_q(k)=q\lfloor k/2\rfloor+(k\bmod 2)$. At strength one
the constant bit is the entire column.

\begin{lemma}[Binary rank]\label{lem:rank}
At distinct nonzero labels any set of at most $k$ columns has full column
rank over $\bit$. Evaluating independent uniform input symbols at those
columns gives independent uniform whole time vectors.
\end{lemma}
\begin{proof}
In a binary dependence the indicated odd power sums vanish. Squaring
preserves the coefficients, so the even sums vanish too. For even $k$
we get powers $1,\ldots,k$; for odd $k$ we get powers $0,\ldots,k-1$
using the constant bit. On $s\le k$ labels the first $s$ equations give
a Vandermonde matrix, with an additional nonsingular diagonal of labels
in the even case. Thus every coefficient vanishes. The resulting linear
map is onto independently in each time coordinate. This is the binary
BCH parity-check argument.
\end{proof}

For nonlinear residuals, rank must survive disclosure of a coefficient
of \emph{every} row. A change of basis turns the initial columns into
unit vectors:
\[
 c=l_9(d),\qquad P=[C_9(d,0)\ \cdots\ C_9(d,c-1)],\qquad
 R_g=P^{-1}C_9(d,c+g).
\]
Binary elimination gives ranks $1,9,10,18,19$ for $P$ in order of
increasing $d$. The verifier computes the basis in \texttt{coordinates}
and tests it in \texttt{check\_codes}. At most $19+320=339$ of the
511 nonzero labels are needed.

\begin{lemma}[Deletion]\label{lem:delete}
After deleting any $e$ coefficient positions, any $s$ distinct $R_g$
with $s+e\le d$ still have rank $s$.
\end{lemma}
\begin{proof}
The transformed first $c$ columns are unit vectors. A dependence after
deletion lifts to a relation on the data columns and at most $e$ of these
unit vectors. Multiplying by $P$ contradicts Lemma~\ref{lem:rank}.
\end{proof}

\subsection{Setup and mask equations}\label{sec:seed}
The independent uniform arrays in Table~\ref{tab:seed} occupy the setup
bus in the following order, low bits first. Within an array, time varies
fastest, then coefficient number.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item For each unordered pair $i<j<n$ in lexicographic order, take
$c$ twelve-bit symbols $E_{ij}$ for the linear stage. Write $E_{ji}=E_{ij}$.
\item For each $r=0,\ldots,n^2-2$, take $c$ twelve-bit symbols $B_r$.
Form $B_{n^2-1}=\sum_{r<n^2-1}B_r$ separately at each coefficient and time
bit. Register this dependent row as well; it consumes no setup bits.
\item For $t=0,\ldots,d-1$, take $l_7(t+1)$ twelve-bit symbols $a_{tw}$
for each $w=0,\ldots,4$, then $l_9(6(t+1))=27(t+1)$ eleven-bit symbols
$b_t$, then a tape $F_t$ of 320 independent bits in coordinate order.
\end{enumerate}
Let $*$ denote all twelve times. At $g=64w+b$ the source computes
\begin{equation}\label{eq:masks}
\begin{aligned}
 A^L_t(*,g)&=\langle a_{tw},C_7(t+1,b)\rangle,\\
 A^N_t(0{:}10,g)&=\langle b_t,C_9(6(t+1),g)\rangle, &
 A^N_t(11,g)&=F_t[g],\\
 Q^L_r(*,g)&=\Big\langle\sum_{j\ne r}E_{rj},C_9(d,g)\Big\rangle
                  +\ind{r<d}A^L_r(*,g),\\
 Q^N_r(*,g)&=\langle B_r,R_g\rangle+\ind{r<d}A^N_r(*,g).
\end{aligned}
\end{equation}
The direct term is absent for $r\ge d$. The first term of each $Q$ is
its residual. Linear edges occur twice and nonlinear residual arrays
sum to zero. This proves the parity condition of~\eqref{eq:cuts} and
hence correctness for every setup. Incident edges let $H^{(L)}$ capture from
primary pins without a global parity cone. The global parity defining the
last $B_r$ crosses a register before any product uses it.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
$d$ & Edges $E$ & Independent $B_r$ & $a_{tw}$ & $b_t$ & Tapes $F_t$ & Total \\
\midrule
1 & 12 & 36 & 60 & 297 & 320 & 725 \\
2 & 324 & 864 & 480 & 891 & 640 & 3,199 \\
3 & 720 & 1,800 & 960 & 1,782 & 960 & 6,222 \\
4 & 2,160 & 5,184 & 1,800 & 2,970 & 1,280 & 13,394 \\
5 & 3,420 & 7,980 & 2,700 & 4,455 & 1,600 & 20,155 \\
\bottomrule
\end{tabular*}
\caption{Independent private bits supplied at capture. Working registers
and derived parity storage are charged to area, not to entropy.}
\label{tab:seed}
\end{table}

\paragraph{Uniform output sharing.}
The first $d$ outputs are $D(F_t)$. Each diffusion word map is invertible:
its binary rotation polynomial has odd weight, hence is coprime to
$z^{64}+1=(z+1)^{64}$. The verifier also checks the five matrix ranks.
Thus these outputs are independent uniform 320-bit vectors. Equation~\eqref{eq:decode}
fixes the remaining output, proving uniformity on the required XOR coset.

\subsection{Evaluating the source in hardware}\label{sec:shift}
On \texttt{start}, the linear logic takes the first bit of each time symbol
directly from the pins. Only the remaining eleven bits need storage for
later rounds. The nonlinear logic reads coefficients from FFs loaded at
capture. A public mux substitutes the selected tile of $F_t$ in the final
round. The counts include all selectors.

The full-width source computes the parities directly. At smaller widths,
write $v_i$ for the column at offset $i$ in a nonlinear table and define
$T_K$ by $v_{i+K}=T_Kv_i$. In a direct table the block for odd exponent
$j$ multiplies by $\alpha_9^{jK}$. The residual table conjugates the
label shift by $P$: column $j$ of $T_K$ is $P^{-1}C_9(d,j+K)$ for
$0\le j<c$. A constant bit in the raw code stays constant. Rather than
shift the table, the circuit starts with the selected coefficients $u$
and advances the working vector by $T_K^{\mathsf T}$ between tiles, since
\[
 \langle (T_K^{\mathsf T})^j u,v_i\rangle
 =\langle u,T_K^j v_i\rangle=\langle u,v_{i+jK}\rangle.
\]
Each working register belongs to one residual row or one direct bank.
The circuit shares partial XORs only within a single constant linear map.
There is no secret address or uncounted memory port.

\section{Simulating the joint observation}\label{sec:simulation}

A probe before a row register and a probe after it pose different
simulation problems. For a marked row we disclose its mask source, so the
simulator must reproduce its data. A column observation reveals many
registered rows, but once the marked entries are known, only the parity
of the others is fixed. We derive the conditional law of these columns
and then the joint law of the slots needed in both cases. Every disclosure
covers the full history.

\subsection{Physical cones and requests}\label{sec:requests}
A \emph{bank} $t$ contains all $a_{tw}$, $b_t$ and $F_t$. An \emph{erasure}
$j$ gives coefficient $j$ of every nonlinear residual row at all times.
A \emph{row} request marks $(r,g)$ in a stage. A \emph{column} request
gives every $H^{(S)}_r$ at one $g$. Table~\ref{tab:cones} assigns one such
disclosure to a physical observation. Public logic needs none.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.585\linewidth} >{\raggedright\arraybackslash}p{.38\linewidth}@{}}
\toprule
Physical location or update & Sufficient disclosure \\
\midrule
Direct seed, storage, selection, working logic or direct-slot FF & Bank $t$ \\
Nonlinear residual pin or setup FF update, including the last row's parity XOR & Erasure $j$ at that coefficient \\
Linear edge pin, selection, storage or incident-edge XOR & Linear row at a common endpoint \\
Nonlinear residual lookup or working update after setup storage & Nonlinear row with that index \\
$H^{(S)}$ D, row mask or data, including old Q and enable feedback & Row $(r,g)$ in stage $S$ \\
$H^{(S)}$ Q alone, reduction logic, $U^{(S)}_d$ D or Q & Column $g$ in stage $S$ \\
Input pin, feedback mux, diffusion or internal $Y_i$ update & Linear row $(i,g)$ at the matching coordinate \\
External $Y_i$ Q & Output index $i$ \\
\bottomrule
\end{tabular}
\caption{Enlarging the view. A source wire with several destinations can
use any matching destination consistent with its row.}
\label{tab:cones}
\end{table}

The disclosure for a linear mark includes every edge array incident to
$r$; for a nonlinear mark it includes $B_r$, even for the dependent row.
For $r<d$ it also includes the direct source of that stage at $r$.
Both marks require the selected data inputs at all times. A working update sees
the previous vector and the selected time coefficient within the same
row or bank. A setup parity XOR cannot reach a data gate without an FF.

In particular, an $H^{(L)}$ D observation may see $X_r$ as well as the three
rotated inputs of $U^{(N)}_r$ in each relevant word through the other mux
arm. Every diffusion bit occurs in the linear row at its own position,
so this enlargement also covers input pins and internal output updates.
A disabled $H^{(N)}$ cone can see masks for other tiles, but still from its
own residual row and, where present, its own direct bank. Old $H$ follows
from earlier captures at the same location; old $U_d$ follows from earlier
columns. Old $Y_i$ is zero or the final diffusion already requested.
These observations also account for the hold and clear gates introduced
by the cell expansion in Section~\ref{sec:mapping}.

Let $b_0$ count bank and erasure observations together, $e$ the distinct
erasures, $r_S$ the row requests with multiplicity, $M_S$ the set of
marked row indices and $\mathcal C_S$ the set of observed columns in
stage $S$, of size $c_S$. Then
\begin{equation}\label{eq:budget}
 e\le b_0,\qquad b_0+r_L+r_N+c_L+c_N\le p,\qquad
 \mathcal I=M_L,\quad |\mathcal I|\le p.
\end{equation}
No value observed at run time is needed to choose $\mathcal I$.

\subsection{Closing the requests at the slot registers}
Marking a row reveals its mask even at a column observed elsewhere in
that row. The simulator therefore needs the actual data at every such
intersection. In each stage it adds $M_S\times\mathcal C_S$ to the
original pairs. The resulting requests stop at the slot registers.
\begin{itemize}
\setlength{\itemsep}{3pt}
\item A nonlinear pair $(r,g)$ requires position $64w+(g\bmod64)$
in slot $\lambda_w(r)$ of $U^{(L)}$ for each of the five words, at every time.
\item A linear pair $(r,64w+b)$ needs $X_r$ and the feedback from
slot $r$ of $U^{(N)}$. The sets of required words for $w=0,\ldots,4$ are
$\{0,4\},\{1\},\{1,2\},\{3\},\{3,4\}$, respectively. In each required
word $w'$ the positions are $b,b+\rho_{w'},b+\sigma_{w'}$ modulo 64, at
most six positions in one slot at each time, including time 11 for
disabled feedback.
\item Each column requests $U^{(S)}_d(*,g)$. Each external output request
takes the full corresponding final slot before diffusion.
\end{itemize}

\subsection{Conditional distribution of a column}\label{sec:column}
Temporarily fix the inputs, all direct sources, all erased coefficients
and the residual disclosures of the marked rows. Equation~\eqref{eq:decode}
then fixes every data contribution $V^S_r$: no hidden residual passes
through a completed reduction into the next stage. Define
\[
 \mathcal W_S=\{v\in\bit^{m_S}: v_r=0\ (r\in M_S),\ \sum_r v_r=0\}.
\]
At least one row is unmarked since $|M_S|\le d<m_S$.

\paragraph{Linear residuals.}
The hidden edge arrays form the complete graph on unmarked vertices.
Its binary incidence image is $\mathcal W_L$: the edges of a star at
any free vertex generate the even vectors on those vertices. By
Lemma~\ref{lem:rank}, each free edge supplies independent uniform time
vectors at all $c_L\le d$ observed positions. Conditional on the disclosed
edges, the incident sums are therefore uniform translates of independent
copies of $\mathcal W_L$ across columns and times. With just one free
vertex the subspace is zero, as required.

\paragraph{Nonlinear residuals.}
At each coefficient the residuals are uniform on the sum-zero space.
Fixing the marked entries leaves a uniform translate of $\mathcal W_N$:
all free entries but one are arbitrary and parity fixes the last. This
also holds when the dependent row is marked. Distinct unerased
coefficients remain independent. Since $c_N+e\le d$, Lemma~\ref{lem:delete}
makes evaluation onto the $c_N$ columns surjective after the erasures.
The map acts on each basis component of $\mathcal W_N$ at each time
bit. The erased coefficients contribute only a known translation.

\paragraph{Sampling rule.}
In each observed column the simulator computes the marked $H$ entries
exactly and draws independent uniform twelve-bit vectors for all but one
free row. The remaining vector makes the column XOR $U^{(S)}_d(*,g)$. The parity
condition is necessary by~\eqref{eq:cuts} and sufficient by the subspace
argument. The two stages have independent hidden residuals. This sampling
rule depends only on the disclosed sources and requested slots. We may
therefore integrate out the undisclosed direct values on which we
temporarily conditioned.

\subsection{The joint law of the requested slots}\label{sec:slots}
A row request can reach one bit per word of $L$ but six bits across $N$.
We therefore group by word in the first case and across all 320 positions
in the second, with $q_L=1$, $q_N=6$. In one group of $S$, write $\mathcal F$
for its disclosed direct indices and $J$ for its distinct requested
last-slot coordinates before adding external outputs. Of the $r_{\bar S}$
row observations in the opposite stage, let $z$ select slot $d$ in this
group. The selector is $\lambda_w(r)$ for a linear word and the linear
row index $r$ for the nonlinear group. For $q=q_S$ we have
\begin{equation}\label{eq:slots}
\begin{aligned}
 |\mathcal F|&\le b_0+r_S+r_{\bar S}-z,\\
 |J|&\le c_S+qz+q\ind{z>0}c_{\bar S},\\
 |\mathcal F|+\lceil |J|/q\rceil
 &\le b_0+r_S+r_{\bar S}+c_S+c_{\bar S}\le p.
\end{aligned}
\end{equation}
The first inequality grants a whole group source for every direct selector. A bank
or a row in $S$ costs at most one such index; charging erasures too only
weakens the bound. Closing under opposing columns does not change any
selector. At one such column all marked nonlinear rows selecting the last
slot of a given word need the \emph{same} bit of that word. All marked
linear rows selecting the last slot need the same footprint of at most
six rotated bits. Hence each extra opposing column costs at most $q$
positions, not $q$ times the number of marks. This proves the second
line; taking the ceiling gives the third.

Let $u=d-|\mathcal F|$. If $J$ is nonempty then $u\ge1$. The largest
undisclosed zero-based index $t$ satisfies $t+1\ge u$. Its independent
array has strength $t+1$ for the linear word or $6(t+1)$ for the first
eleven times of the nonlinear group. By~\eqref{eq:slots}, $|J|\le qu$.
Lemma~\ref{lem:rank} therefore makes this array alone uniform on all of
$J$ jointly over those times. We can fix every other summand. The five
linear word arrays are independent even for the same index. Nonlinear
arrays, terminal tapes and residual sources are independent of them.
Translation by $W^S_h$ in~\eqref{eq:decode} gives the required independent
uniform last-slot symbols conditional on the disclosures. We have not
assumed independence of the expanded mask array.

\paragraph{The terminal tape.}
At time 11 in $N$, disclose also the tapes for $O\setminus\{d\}$. If an
internal last-slot request exists, inequality~\eqref{eq:slots} left at
least $d-p+1$ direct tapes undisclosed before adding outputs. At most
$d-p$ of them are now requested. If only the output needs slot $d$, its
presence in $O$ permits at most $d-p-1$ additional direct tapes. In either
case one independent uniform tape remains to mask the union of all needed
final last-slot positions. If no last slot is needed, all direct tapes
may be given. Coincident requests always use the same sampled bits.

\subsection{Assembling the transcript}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
To preserve overlaps, including the parity row, the simulator draws one
dummy setup. It retains only the disclosed sources, marked projections
and revealed direct groups, discarding the other values before sampling
the requested last slots as in Section~\ref{sec:slots}. Reading only
$X_{\mathcal I}$, it computes the marked data, completes the columns by
Section~\ref{sec:column} and applies diffusion for external requests.

The induction in the order $L_0,N_0,\ldots,L_{11},N_{11}$ tracks the law
of the partial transcript \emph{jointly with the sampled slot table}.
The first marked linear rows use the allowed input shares. Later linear
rows use preceding nonlinear slots through the specified rotations.
Nonlinear rows use same-round linear slots. In each case these are the
actual requested data, and the conditional column rule gives exactly the
extension with the other hidden data integrated out. Replaying the public
phases determines the holds, partially overwritten tiles and unselected
mux arms at every edge. The physical view is a deterministic restriction
of this enlarged history. Equation~\eqref{eq:budget} bounds its input
indices. Together with decoding and uniformity, this proves the theorem.
\end{proof}

For successive independently initialized instances the indices propagate
backwards: upstream output requests include the inputs needed downstream.
Sampling proceeds forwards with one copy at fanouts. Fixed-input simulation
permits correlated input shares. This argument requires the registered
interface, independent setups and a common global budget. It does not
confer a separate composition guarantee on an internal row or reduction.

\section{Which costs are necessary?}\label{sec:bounds}
\subsection{Entropy at the interface}

Even when the adversary requests only output shares, fixed-input
simulation imposes an entropy cost on the interface.

\begin{proposition}\label{prop:entropy}
For a permutation on 320 bits with $d+1$ XOR output shares, correctness
and fixed-input SNI force uniform output sharing. If no independent bits
arrive online, at least $320d$ bits of private setup entropy are necessary.
\end{proposition}
\begin{proof}
For a fixed decoded output $y$, deleting any one share leaves a tuple
whose missing entry is determined by $y$. Thus the probability of the
full tuple is the marginal probability of the retained $d$ entries.
With zero internal probes SNI makes this marginal independent of the
input tuple. In particular the full-tuple probability for a given $y$
does not depend on the input sharing. Since every $y$ is attainable,
changing just the omitted entry and choosing an input for the new XOR
preserves this probability. Such changes connect all tuples. Each coset
has $2^{320d}$ members, so their probabilities are $2^{-320d}$. For fixed
inputs this entropy must come from private setup.
\end{proof}

The third-order floor of 960 bits accounts only for the outputs. The
6,222 setup bits average 518.5 per round, yet each round applies 6,400
row-mask bits and 1,920 direct-slot bits. Uniform input sharing outside
the core would cost another 960 independent bits, bringing the total to 7,182.

Even the deterministic fixed-input PINI condition alone would imply
$Y_i=g_i(X_i)$ by requesting a single output with no internal probes.
Varying two shares over $u,v$ and comparing with their zero settings
would give $f(u+v)=f(u)+f(v)+f(0)$ for the decoded map $f$, hence an
affine function. These statements do not concern schemes that require a
prescribed random input encoding.

\subsection{Bounds specific to the architecture}
With two register cuts per stage, one $K$-wide nonlinear mask source and
fixed data rows, one edge takes $H^{(L)}$ to $U^{(L)}_d$. At least $B$ loads
follow for the nonlinear rows, then one edge for $U^{(N)}_d$ and one for
the next $H^{(L)}$ or the final $Y$. Feedback prevents an earlier start,
so the schedule attains the bound of $12(B+3)$ intervals. A 64-clock
deadline requires $B\le2$, or $K\ge160$; 24 clocks would require different
cuts or dependencies.

With one selector per word and one ordered product per word pair in a
row, $(\sum_i a_i)(\sum_j b_j)$ contains $n^2$ distinct monomials in
independent variables. Linear reduction needs them all. Our parallel
round uses exactly $n^2$ nonlinear rows and $320n^2$ secret ANDs. The
specified arrays require $320(n^2+4n)$ FFs before control or source
storage, or 10,240 at order three. Reusing a data gate across coordinates
would also change the predecessor sets in Section~\ref{sec:requests}.

\subsection{Dimensions of the binary sources}
With no marked rows, sampling a uniform parity coset of $m_S$ twelve-bit
symbols jointly at $d$ columns costs at least $12d(m_S-1)$ residual bits
given the direct sources. At order three this rule alone requires 108 for
$L$ and 540 for $N$, versus 720 and 1,800 used.

For a binary table with 320 columns of strength $d$, the dimension
floors at orders one to five are $1,9,10,16,17$. For strength one the
column must be nonzero. At two the columns must also be distinct. At
three, translating the column set by any member yields a disjoint set,
since an intersection would give a zero column or a three-term
dependence. Hence $2^c\ge640$. At four the sums of zero, one or two
distinct columns are all different, so $2^c\ge1+320+\binom{320}{2}$.
At five, quotient by any one column: the other 319 retain strength four,
giving $2^{c-1}\ge1+319+\binom{319}{2}$. The residual dimensions
$1,9,10,18,19$ meet the first three floors.

Nonlinear direct bank $j-1$ has strength $6j$, so distinct subsets of at
most $3j$ positions have distinct sums. Its width is at least
$\lceil\log_2\sum_{i=0}^{3j}\binom{320}{i}\rceil$, giving
$23,41,57,71,85$ against $27,54,81,108,135$ used. A joint code need not
meet these per-bank bounds.

\section{Counting gates and registers}\label{sec:cost}
\subsection{Logical graph}
The setup cost and the register count differ because the circuit uses
some bits immediately and stores others in derived form. With $m=n^2$,
$c=l_9(d)$ and $B=\lceil320/K\rceil$, let $a$ count linear time symbols,
$b$ nonterminal nonlinear direct symbols, $s$ independent setup bits and
$v$ the working FFs needed between tiles:
\begin{align*}
 a&=c\binom n2+5\sum_{j=1}^d l_7(j), & b&=27\binom n2,\\
 s&=12\bigl(a+(m-1)c\bigr)+11b+320d, & v&=\ind{B>1}(mc+b).
\end{align*}
The first linear slice is consumed at capture, so only $s-a$ independent
bits require storage. The derived nonlinear parity needs another $12c$
FFs. The controller has $B+3$ phase FFs, twelve round FFs and one valid FF.

\paragraph{Cost of constant tables.}
For a width-$u$ input and output masks $v_i$, the table uses one block
if $u\le10$. Otherwise it partitions the input from the low end into
blocks of six, possibly fewer in the last block. Recombining the nonempty
blocks of an output costs one XOR fewer than their number. Within a block,
clearing the lowest set bit recursively expresses each requested parity as
the XOR of that bit and a smaller parity. We charge once per distinct
nonsingleton submask visited. The sum over Table~\ref{tab:linear} gives
$C$, with no sharing across tables.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrl@{}}
\toprule
Table & Copies & Input width & Output masks \\
\midrule
Linear residual & $n$ & $c$ & $C_9(d,g)$, $0\le g<320$ \\
Linear direct, each $j$ & 5 & $l_7(j)$ & $C_7(j,i)$, $0\le i<64$ \\
Nonlinear residual & $m$ & $c$ & $R_i$, $0\le i<K$ \\
Nonlinear direct, each $j$ & 1 & $27j$ & $C_9(6j,i)$, $0\le i<K$ \\
\bottomrule
\end{tabular*}
\caption{Lookup costs for $1\le j\le d$. If $B>1$, add one shift table
per nonlinear copy at the same input width, using the columns of its
$T_K$. At full width $C$ is 1,447, 9,480, 20,500, 41,097 and 66,918
XORs, respectively.}
\label{tab:linear}
\end{table}

With $X,A,I,M,F$ denoting XOR2, AND2, inverter, explicit MUX2 and FF
counts before control expansion, the graph has
\begin{equation}\label{eq:counts}
\begin{aligned}
 X_{\rm data}&=1152n+8+192m+320\bigl(2(n+m)-2\bigr),\\
 X_{\rm source}&=C+12c(m-2)+nc(d-1)+d(320+K)+B-1,\\
 X&=X_{\rm data}+X_{\rm source}+44,\qquad A=320m+3,\qquad I=385,\\
 M&=320n+11(a+mc)+10b+320d+v,\\
 F&=320(m+4n)+s-a+12c+v+B+16.
\end{aligned}
\end{equation}
The $1152n$ term combines $192n$ preprocessing, $320n$ linear inclusions
and $640n$ diffusion XORs. The byte costs eight, the row-local post-map
costs $192m$, and masking and reduction give the remaining data term.
Source terms after $C$ count setup parity, incident edges, direct terms
and the working enable. The tapes need $d(320-K)$ tile muxes and $dK$
terminal muxes. The public controller, including the eight-round option,
costs 44 XORs, three ANDs and one inverter. The other 384 inverters
complement operands and implement the post-map.

\subsection{Mapping to Nangate45 cells}\label{sec:mapping}
We use the Nangate45 typical Liberty library at 1.1 V and $25\,^{\circ}$C
\cite{lib}. All our Nangate45 GE counts are \emph{exact pre-P\&R unbuffered
structural cell inventories}. They are not timing-closed post-place-and-route
ASIC synthesis areas. The conversion is deterministic, without logic
optimization. Table~\ref{tab:cells} gives the expansion and the five
full-width inventories. Computation uses integer thousandths of a square
micrometre and rational multiples of \texttt{NAND2\_X1}.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrcrrrrr@{}}
\toprule
Cell & $\mu\mathrm m^2$ & GE & Count & $d=1$ & $d=2$ & $d=3$ & $d=4$ & $d=5$ \\
\midrule
\texttt{AND2\_X1} & 1.064 & $4/3$ & $A+F$ & 5,871 & 12,860 & 21,582 & 35,700 & 50,613 \\
\texttt{XOR2\_X1} & 1.596 & 2 & $X$ & 8,435 & 23,819 & 44,072 & 78,067 & 118,442 \\
\texttt{INV\_X1} & 0.532 & $2/3$ & $I+1$ & 386 & 386 & 386 & 386 & 386 \\
\texttt{MUX2\_X1} & 1.862 & $7/3$ & $M+E$ & 5,923 & 14,010 & 23,614 & 41,852 & 59,789 \\
\texttt{DFF\_X1} & 4.522 & $17/3$ & $F$ & 4,588 & 9,977 & 16,459 & 27,697 & 39,090 \\
\bottomrule
\end{tabular*}
\medskip

\begin{tabular*}{.83\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$d$ & Enabled FFs $E$ & Sum of cell areas ($\mu\mathrm m^2$) & Exact GE \\
\midrule
1 & 4,583  & 51,689.918  & 64,774\third \\
2 & 9,972  & 123,106.130 & 154,268\third \\
3 & 16,454 & 211,904.378 & 265,544\third \\
4 & 27,692 & 365,959.342 & 458,595\twothirds \\
5 & 39,085 & 531,183.114 & 665,643 \\
\bottomrule
\end{tabular*}
\caption{Unbuffered cell expansion at 48 clocks. NAND2 and NOR2 have
area 0.798 and XNOR2 has area 1.596 in the same units. None of these
three is instantiated.}
\label{tab:cells}
\end{table}

There is no native \texttt{DFFE\_X1}. All but the phase and valid FFs
have enables, so $E=F-(B+4)$. For each enabled FF the mux selects between
old Q on A and new D on B, using enable on S. For every FF, AND the data
with a common inverted \texttt{rst} before D. This makes clear synchronous
and dominant. The positive AND output is named \texttt{ZN}. Thus
\begin{equation}\label{eq:ge}
 \GE=\frac{4(A+F)+6X+2(I+1)+7(M+E)+17F}{3}.
\end{equation}

\paragraph{Why the unbuffered network is not a physical implementation.}
At $d=5$, $K=320$, a single reset inverter fans out to 39,090 flip-flops
through their synchronous-clear AND gates. At approximately 0.9746 fF per
\texttt{AND2\_X1} A2 input~\cite{databook}, the pin load alone is
\[
 39{,}090\times0.9746\ \mathrm{fF}\simeq38.10\ \mathrm{pF},
\]
before routing. The \texttt{INV\_X1} timing table extends only to 60.73 fF.
This network requires substantial buffering and distribution. Clock,
enable and phase nets likewise need physical fanout analysis. Equation~\eqref{eq:ge}
does not include buffers, a clock tree, routing, hold repair, tie cells,
pads or the entropy source outside the core. No Yosys optimization, static
timing closure or placement and routing underlies these numbers. A changed
netlist would also require renewed checks of register cuts and mask domains.

\subsection{Width, latency and the earlier implementation}\label{sec:width}
Table~\ref{tab:width} covers every generated configuration. Narrowing the
source removes parallel XORs but adds working FFs, shift tables and muxes.
The mask distribution and the amount of independent setup do not change.
In particular, $K=18$ retains the earlier 252-clock budget without
reverting to the earlier architecture.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrr@{}}
\toprule
$d$ & $K$ & Clocks & Depth & XOR2 & FF & AND2 & MUX2 & Setup & Exact GE \\
\midrule
1 & 320 & 48 & 21 & 8,435 & 4,588 & 1,283 & 1,340 & 725 & 64,774\third \\
  & 160 & 60 & 13 & 7,730 & 4,620 & 1,283 & 1,371 & 725 & 63,733 \\
  & 80 & 84 & 13 & 7,328 & 4,622 & 1,283 & 1,371 & 725 & 62,943 \\
  & 40 & 132 & 13 & 7,068 & 4,626 & 1,283 & 1,371 & 725 & 62,451 \\
  & 18 & 252 & 20 & 6,899 & 4,636 & 1,283 & 1,371 & 725 & 62,183 \\
\midrule
2 & 320 & 48 & 22 & 23,819 & 9,977 & 2,883 & 4,038 & 3,199 & 154,268\third \\
  & 160 & 60 & 21 & 20,820 & 10,140 & 2,883 & 4,200 & 3,199 & 150,167\third \\
  & 80 & 84 & 21 & 18,883 & 10,142 & 2,883 & 4,200 & 3,199 & 146,307\third \\
  & 40 & 132 & 21 & 17,458 & 10,146 & 2,883 & 4,200 & 3,199 & 143,485\third \\
  & 18 & 252 & 21 & 16,350 & 10,156 & 2,883 & 4,200 & 3,199 & 141,339\third \\
\midrule
3 & 320 & 48 & 23 & 44,072 & 16,459 & 5,123 & 7,160 & 6,222 & 265,544\third \\
  & 160 & 60 & 23 & 37,160 & 16,782 & 5,123 & 7,482 & 6,222 & 255,484 \\
  & 80 & 84 & 23 & 32,717 & 16,784 & 5,123 & 7,482 & 6,222 & 246,612 \\
  & 40 & 132 & 23 & 29,836 & 16,788 & 5,123 & 7,482 & 6,222 & 240,878 \\
  & 18 & 252 & 23 & 27,562 & 16,798 & 5,123 & 7,482 & 6,222 & 236,400 \\
\midrule
4 & 320 & 48 & 23 & 78,067 & 27,697 & 8,003 & 14,160 & 13,394 & 458,595\twothirds \\
  & 160 & 60 & 22 & 65,701 & 28,418 & 8,003 & 14,880 & 13,394 & 442,270\twothirds \\
  & 80 & 84 & 22 & 58,205 & 28,420 & 8,003 & 14,880 & 13,394 & 427,292\twothirds \\
  & 40 & 132 & 22 & 52,945 & 28,424 & 8,003 & 14,880 & 13,394 & 416,800\twothirds \\
  & 18 & 252 & 22 & 49,032 & 28,434 & 8,003 & 14,880 & 13,394 & 409,044\twothirds \\
\midrule
5 & 320 & 48 & 23 & 118,442 & 39,090 & 11,523 & 20,704 & 20,155 & 665,643 \\
  & 160 & 60 & 23 & 98,233 & 40,180 & 11,523 & 21,793 & 20,155 & 637,937 \\
  & 80 & 84 & 23 & 85,654 & 40,182 & 11,523 & 21,793 & 20,155 & 612,793 \\
  & 40 & 132 & 23 & 77,266 & 40,186 & 11,523 & 21,793 & 20,155 & 596,045 \\
  & 18 & 252 & 23 & 70,336 & 40,196 & 11,523 & 21,793 & 20,155 & 582,255 \\
\bottomrule
\end{tabular*}
\caption{The 25 configurations with functional regressions. Logical
counts precede FF control expansion; each has 385 inverters. Depth counts
combinational primitive levels including public and source logic, with a
mux as one level. It is not a delay measurement. Setup is in bits per call.
GE includes the control expansion of~\eqref{eq:ge}.}
\label{tab:width}
\end{table}

\paragraph{The area--latency frontier.}
For each order we evaluate~\eqref{eq:counts} and~\eqref{eq:ge} at every
integer $1\le K\le320$. At each latency we minimize GE, breaking ties by
smaller $K$, then retain only strict area improvements as latency grows.
Of the 1,600 points, 22, 31, 33, 34 and 35 per order are nondominated.
Within this template $K=160$ minimizes GE at every order under a 64-clock
deadline: the next latency after 60 is 72. Table~\ref{tab:frontier} gives
the third-order frontier through 252 clocks. Only the configurations in
Table~\ref{tab:width} were simulated.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{\qquad}rrrrr@{}}
\toprule
Clocks & $K$ & XOR2 & FF & GE & Clocks & $K$ & XOR2 & FF & GE \\
\midrule
48 & 320 & 44,072 & 16,459 & 265,544\third & 156 & 32 & 29,072 & 16,790 & 239,364 \\
60 & 160 & 37,160 & 16,782 & 255,484 & 168 & 30 & 28,743 & 16,791 & 238,713 \\
72 & 109 & 34,328 & 16,783 & 249,827 & 180 & 27 & 28,610 & 16,792 & 238,454 \\
84 & 80 & 32,717 & 16,784 & 246,612 & 192 & 25 & 28,464 & 16,793 & 238,169 \\
96 & 64 & 31,054 & 16,785 & 243,293 & 204 & 23 & 28,222 & 16,794 & 237,692 \\
108 & 58 & 30,946 & 16,786 & 243,084 & 216 & 22 & 28,116 & 16,795 & 237,487 \\
120 & 47 & 30,393 & 16,787 & 241,985 & 228 & 20 & 27,810 & 16,796 & 236,882 \\
132 & 40 & 29,836 & 16,788 & 240,878 & 240 & 19 & 27,625 & 16,797 & 236,519 \\
144 & 36 & 29,254 & 16,789 & 239,721 & 252 & 18 & 27,562 & 16,798 & 236,400 \\
\bottomrule
\end{tabular*}
\caption{Third-order analytical frontier through 252 clocks, read down
the left half first. Nonmonotone table-sharing costs explain widths such
as 109 rather than the smallest width allowing three tiles.}
\label{tab:frontier}
\end{table}

\paragraph{A like-for-like comparison at order three.}
The serialized $K=20$ graph in v1.0.0~\cite{previous} used 48,486 XORs,
19,618 ANDs, 385 inverters, 1,551 explicit muxes and 16,871 FFs. Of
these, 14,929 were enabled and 1,942 unconditional. Applying
\eqref{eq:ge} to the actual enables rather than charging every FF for a
mux gives 279,937 GE, a reconstruction rather than a physical measurement.
The 48-clock circuit saves 4,414 XORs, 14,495 ANDs and 412 FFs but adds
5,609 explicit muxes and 4,236 setup bits. The reductions in GE and in
GE times capture-to-valid intervals (48 versus 252) are respectively
\begin{align*}
 1-\frac{796{,}633/3}{279{,}937}&\simeq5.14\%, &
 1-\frac{12{,}746{,}128}{70{,}544{,}124}&\simeq81.93\%.
\end{align*}
At full width the third-order circuit uses 44,072 two-input XORs and
16,459 FFs, leaving margins of 5,928 and 3,541 below the respective
ceilings of 50,000 and 20,000. The 60-clock alternative also fits.
Orders four and five cannot meet both ceilings at any evaluated width.

\section{Comparison with prior work}\label{sec:related}
The cost of a random bit depends on where it enters the circuit. We
distinguish setup at capture from bits supplied per product or active
cycle. These comparisons are not premises for Theorem~\ref{thm:main}.
\subsection{Where the randomness comes from}

\paragraph{Hardware without fresh round randomness.}
Daemen's Changing of the Guards technique~\cite{guards} exploits the
structure of a sharing to maintain uniformity. Prasad, Mendel, Schl\"affer
and Nagpal~\cite[Table~3]{prasad} rearrange linear layers and extend this
approach to second order, using a SAT solver to satisfy the resulting
conditions. They report first- and second-order Ascon permutation hardware
with no fresh round randomness: 26.10 and 52.63 kGE, respectively, at
two cycles per round, or one if both clock edges are used. Their synthesis uses
the \texttt{lsi\_10k} library. They verify the first two rounds with
CocoAlma and assess leakage over twelve rounds with $t$-tests. Our
four-interval round is slower in cycle count. Our proof instead explains
one joint twelve-round trace, including observations inside a separately
initialized mask source, for arbitrary fixed inputs up to order five.

\paragraph{Deterministic software.}
Gigerl, Mendel, Schl\"affer and Primas~\cite{gigerl} study second-order
software Ascon. Jahandideh, Mennink and Batina~\cite{jmb} give composition
theorems in which diffusion acts as a refresh circuit, drawing on entropy
already present in the initial sharing. Their first- and second-order
Ascon implementations are in software. Here diffusion instead determines
the six-coordinate feedback request in~\eqref{eq:slots}. We do not credit
the fixed input tuple with any entropy.

Jahandideh, Schoone and Batina~\cite{jsb} cluster shares to control
overlap between deterministic higher-order multiplication gadgets. A
deterministically generated sharing of zero restores uniformity in their
uniform variant. Their third-order software Ascon result uses the standard
probing model; a glitch-extended property of a multiplier is a separate
statement. Our theorem includes combinational cones and successive values
at the same physical location. Proposition~\ref{prop:entropy} does not
rule out these deterministic schemes: their input-sharing assumptions
differ from ours.

\subsection{Reported hardware measurements}
Table~\ref{tab:literature} separates the units of two full-paper
comparisons. A mode engine, a permutation and one S-box have different
boundaries. In particular, we do not treat a reported randomness column
as our per-invocation setup length.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlrr@{}}
\toprule
Implementation & $d$ & Latency & Area & Randomness \\
\midrule
\multicolumn{5}{@{}l}{Mirigaldi, Martina and Masera~\cite[Table~II]{mmm}: configurable Ascon}\\
\addlinespace[2pt]
Mode engine & 1 & 2 cycles/round & 24.5 kGE & $0^{*}$ bits/cycle \\
Mode engine & 2 & 2 cycles/round & 30.2 kGE & $0^{*}$ bits/cycle \\
Mode engine & 5 & 2 cycles/round & 47.3 kGE & 4,800 bits/cycle \\
\midrule
\multicolumn{5}{@{}l}{Wu, Fan, Liu, Wang and Wang~\cite[Tables~1 and~2]{wu}: first-order OPINI}\\
\addlinespace[2pt]
HPC4 Ascon S-box & 1 & 1 cycle & 583 GE & 25 bits \\
GOM Ascon S-box & 1 & 1 cycle & 460 GE & 18 bits \\
HPC4 \ascon & 1 & 12 cycles & 41.98 kGE & 1,600 bits \\
GOM \ascon & 1 & 12 cycles & 34.24 kGE & 1,152 bits \\
\bottomrule
\end{tabular*}
\caption{Reported figures in the cited editions' units. The asterisk denotes
Changing of the Guards. The OPINI rows reproduce the reported randomness
field in bits; the two permutation rows are direct measurements, not
extrapolations from S-boxes.}
\label{tab:literature}
\end{table}

Mirigaldi, Martina and Masera repurpose protection hardware for parallel
bulk processing. Their leakage experiments focus on orders one and two,
the configurations with zero reported fresh bits per cycle. The fifth-order
configuration requires 4,800 bits per cycle. In contrast, our fifth-order
permutation receives 20,155 private bits at capture and none thereafter;
it does not implement bulk mode processing. The zero entries at low order
do not by themselves specify a fixed-input SNI interface.

Wu, Fan, Liu, Wang and Wang report a 21\% area saving for the S-box and
an 18\% saving for the full permutation relative to HPC4. Their first-order
GOM permutation needs only twelve cycles, versus our 48. Neither the area
percentages nor the OPINI result supply a higher-order measurement. We
make no claim to priority for eliminating fresh round randomness, or to
the fastest or smallest masked Ascon implementation.

\subsection{Domain-oriented masking and hardware private circuits}
Gro\ss{}, Mangard and Korak introduced domain-oriented masking
(DOM)~\cite{dom}. For the parallel first-order DOM Ascon design of
Gro\ss{} and Mangard~\cite{gm}, Gro\ss{}, Iusupov and Bloem~\cite[Table~1]{gib}
list 28.89 kGE, three cycles per round and 320 bits per active cycle.
For the first- and second-order DOM Ascon
implementations, Mohajerani et al.~\cite[Table~6]{benchmark} credit
Robert Primas and Rishub Nagpal as the primary hardware designers.
The Graz release~\cite{graz} labels its products independent-input DOM.
Dependent inputs require distinct accounting: Uhle, Stolz and Moradi
\cite{uhle} distinguish a two-bit optimized first-order form from the
generic three-bit form, or 640 versus 960 bits for 320 products.

Cassiers, Gr\'egoire, Levi and Standaert developed hardware private
circuits~\cite{hpc2}; HPC3 is due to Knichel and Moradi~\cite{hpc3}.
Cassiers, Standaert and Verhamme~\cite[Tables~1--3, 6 and~8]{csv} use
share counts where we use order. At orders one to three their single
HPC2 ANDs occupy 86.6, 216 and 402.6 GE, versus 74.6, 177 and 330.6 GE
for HPC3. Their serialized 16-S-box HPC2 Ascon mode takes six cycles per
round (72 for twelve rounds), with 80, 240 or 480 bits per active cycle.
Areas without Trivium are 23.7, 42.0 and 64.8 kGE; including it gives
29.3, 53.9 and 88.4 kGE. Their single-cycle round designs use HPC4, not
HPC3. Multiplying a gadget area by 320 would miss the cost of alignment,
affine layers, control and mask generation.

Two further lines of work target single-cycle-per-round execution at
arbitrary protection order. Nagpal, Gigerl, Primas and Mangard~\cite{sesym}
introduce Self-Synchronized Masking (SESYM), replacing inter-stage
synchronization registers with partial dual-rail encoding built from WDDL
gates and Muller C-elements. Applied to DOM-based Ascon and AES S-boxes,
SESYM achieves single-cycle $d$th-order operation and cuts online
randomness by a factor of $6.4$ relative to GLM-masked Ascon at every
order, while still drawing online randomness and requiring specialized
dual-rail synchronization cells rather than standard single-rail CMOS
registers. Reiter and Moradi~\cite{ohpcc} introduce O-HPCC, an
arbitrary-order, single-cycle, three-input multiplication gadget provably
secure under O-PINI in the glitch-extended robust probing model, enabling
single-cycle-per-round looped implementations of PRESENT, Midori64,
SKINNY and PRINCE under glitch- and transition-extended probing. Their
designs halve clock-cycle latency relative to two-cycle counterparts at
the cost of cubic scaling in online randomness and area. Our \ascon{}
core instead uses standard single-rail logic and four intervals per round
at full width, trading single-cycle round latency for zero online
randomness after capture and a whole-invocation fixed-location proof.

\subsection{A controlled comparison with preloaded random bits}
Table~\ref{tab:wrappers} models 320 parallel products in a fixed-constant
round, reused twelve times. Write $q=n(n-1)$,
$k=q/2$. The HPC2 and HPC3 cross structures~\cite{hpc2,hpc3,compress}
use $n$ diagonals and two ANDs per ordered cross pair. HPC3 adds a
second coin per unordered pair. In the generic dependent-input DOM
template adapted from the pipelined multiplier~\cite{dep}, register
$y_i+b_i$ and $x_i$, multiply each $x_i$
by the sum of the blinded terms, then correct with an independent-input
DOM product of $x$ and $b$. The inner product uses $n^2$ ANDs, $2q$ XORs
and $n^2$ FFs. Blinding and correction add $n$ ANDs, $3n-1$ XORs and
$2n$ FFs. This is a bit-level cost model, not a claim that the blinding
conditions of the field multiplier hold unchanged for bits.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Product & AND & XOR & INV & FF & Bits & Stages \\
\midrule
HPC2 & $n+2q$ & $3q$ & $n$ & $3n+3q+k$ & $k$ & 2 \\
HPC3 & $n+2q$ & $4q$ & $n$ & $2n+2q$ & $2k$ & 1 \\
DOM-dep & $n^2+n$ & $2q+3n-1$ & 0 & $n^2+2n$ & $n+k$ & 1 \\
\bottomrule
\end{tabular*}
\medskip

\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Order three & Clocks & FF & Bits/round & Bits/call & Supplied GE & Preload GE \\
\midrule
HPC2 & 36 & 21,120 & 1,920 & 23,040 & 243,971\third & 459,011\third \\
HPC3 & 24 & 12,800 & 3,840 & 46,080 & 173,998 & 604,078 \\
DOM-dep & 24 & 10,240 & 3,200 & 38,400 & 137,518 & 495,918 \\
\bottomrule
\end{tabular*}
\caption{Analytical templates, not published implementation results.
Top: per product before alignment. Bottom: third-order round wrappers
with external coins or a full tape stored on core before selection. FF
counts exclude tape storage.}
\label{tab:wrappers}
\end{table}

The wrapper adds $1344n$ XORs and 388 inverters. Each product needs $n$
delay FFs per stage and $n$ more at state capture. Each FF costs an
enable mux and synchronous clear, with one shared reset inverter. A
literal tape adds $28/3$ GE per bit stored, or 112 GE per bit of per-round
demand. These templates omit variable control, the random generator,
tape selection and output isolation. With coins supplied, all three at
order three use less area and fewer intervals than our design. Preloading
raises their FF counts to 44,160, 58,880 and 48,640 before selection,
reversing the structural area comparison. Off-core storage, pseudorandom
generation or special sharing rules change the result. These are neither
lower bounds on the families nor security proofs for the wrappers.

\section{Reproduction and scope of verification}\label{sec:checks}
\subsection{Internal checks in the verifier}
The verifier uses only the Python standard library. It runs offline with
embedded inputs and writes only to stdout, even in a read-only directory:
\begin{center}
\texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py}
\end{center}
Table~\ref{tab:checks} gives the sizes of the finite checks. They complement
the algebraic proof; they do not enumerate every input, setup or probe subset.

\paragraph{Proof conditions.}
\texttt{check\_codes} checks the field cycles, power-sum identities,
basis changes, shift maps, surviving-index bound and diffusion ranks.
\texttt{projections} enumerates the allowed sets of marked rows, omitting
one free coordinate in an even-space basis. \texttt{allocations} checks
the counts and last-selector multiplicities in~\eqref{eq:slots} and the
terminal overlaps.

\texttt{check\_lift} checks the ordered selector pairs
and linear inclusions. \texttt{simulate} samples the enlarged view of
Section~\ref{sec:simulation}. Its trials check access to shares and
consistency of overlapping requests, not equality of distributions.
The allocation loops range over counts and overlaps, not physical sites.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
& \multicolumn{2}{c}{Marked sets} & & Source forms & \multicolumn{2}{c}{Capture bits per trace} \\
\cmidrule(lr){2-3}\cmidrule(l){6-7}
$d$ & $L$ & $N$ & Budget cases & p[12] & p[12] & p[8] \\
\midrule
1 & 3 & 5 & 16 & 30,720 & 39,040 & 26,240 \\
2 & 7 & 46 & 72 & 61,440 & 70,080 & 47,040 \\
3 & 15 & 697 & 240 & 99,840 & 108,800 & 72,960 \\
4 & 31 & 15,276 & 660 & 145,920 & 155,200 & 104,000 \\
5 & 63 & 443,704 & 1,584 & 199,680 & 209,280 & 140,160 \\
\bottomrule
\end{tabular*}
\caption{Sizes of finite checks. The first three counts apply per order;
source forms and capture bits apply at each of the five tested widths.}
\label{tab:checks}
\end{table}

\paragraph{Graph and mapping.}
\texttt{check\_cones} propagates dependencies without cancellation through
both mux arms. Source tags group a bank, edge or row and coefficient;
they are not individual pin names. The checker tests allowed dependencies,
register cuts, enables, outputs and setup parity. \texttt{check\_algebra}
checks Boolean polynomials at start and feedback, individual nonlinear
rows, reductions and the decoded product sum. The checks share rotations
and layout definitions with the generator. Since the source is linear
for each public schedule, one basis lane per setup bit suffices to check
all $12\cdot320(n+n^2+2d)$ valid forms $A,Q$ in~\eqref{eq:masks}.
\texttt{counts} prices the graph analytically. \texttt{mapping} checks
the generator's named cell connections against the parsed graph and
counts enable and clear logic; it does not invoke a third-party parser.

\paragraph{SystemVerilog.}
All 25 configurations pass. The restricted \texttt{HDL} parser checks ports, constants,
unique drivers, combinational order, reset, enables, D and Q, and output
connections. Once the register graph matches, the simulator runs the
parsed SystemVerilog, not the reference permutation. It settles the
ancestors of live D inputs, evaluates enables on the old state and commits
simultaneously. A separate structural check covers disabled cones.
The verifier checks the one-hot schedule, constants, output isolation,
valid timing and one post-valid hold edge. Simulation starts at zero;
the reset check covers syntax, not four-state behavior. None of these
internal tests is an independent EDA compilation.

For each mode and configuration, 32 additional lanes exercise all first
S-box inputs. Three use zero, all-one and reproducible pseudorandom setups
for bitwise comparisons of every captured $H,U,Y$ with a separate word
evaluator. Bulk lanes have separately generated input sharings and setup
bits. These reproducible fixtures are not a production entropy source.

\subsection{Test data and the eight-round mode}
The native reference uses the algebraic normal form of SP 800-232,
Eq.~(7)~\cite{nist}. The verifier checks all 32 S-box entries over 256
byte indices and three initialization answers from Tables~12 and~14.
The software Ascon-AEAD128 harness uses little-endian bit numbering and
handles partial payloads, tags, optional nonce masking and failed
decryptions. It also checks the intermediate states of ACVP case 98 and
zero-input permutation references.

\paragraph{Known answers.}
All 1,089/1,089 ascon-c cases~\cite{kat} pass, covering all pairs of
message and associated-data lengths from zero to 32 bytes. From compact
ciphertext and tag data the verifier reconstructs the full answer file
in memory and checks its SHA-256 digest.

The cases use
1,090 distinct p[12] and 100 distinct p[8] inputs. The losslessly embedded
NIST ACVP projection~\cite{acvp} has vector set number 42, cases 1 through
240. All 240/240 pass: 120 encryptions, 60 accepted decryptions and 60
rejections. They call p[12] 480 times and p[8] 92,170 times.

After including the additional reference checks and deduplicating by
round count and complete input, each configuration replays 1,574 distinct
p[12] and 92,271 distinct p[8] calls. Every decoded 320-bit output must
match the state used by the software harness. These replays reuse the
reference permutation; the fixed answers supply the external check.
The software handles mode logic and tag comparison. The hardware implements
only the permutation. These tests are not NIST validation.

\paragraph{Eight-round projection.}
Setting \texttt{p8}=1 at capture starts the controller at constant index
four. The first $L$ uses pin time zero, later $L$ stages use times 5
through 11, and $N$ uses times 4 through 11. These are projections onto
distinct times of the respective symbol arrays. The same simulation
applies, with the same final tape and $8(B+3)$ intervals. Each call still
needs independent setup.

\subsection{Reproducing the tables and hardware}
All five commands write to stdout; the first three use full width at order three.
The script \texttt{verify.py} and archive are on \href{https://github.com/zxcipo753/compact-zero-online-randomness-glitch-robust-masked-ascon-p12}{GitHub} and Zenodo (\doi{10.5281/zenodo.25909801}).
\begin{quote}\small
\begin{verbatim}
python3 -I -B -W error verify.py --emit sv --order 3 --width 320
python3 -I -B -W error verify.py --emit mapped --order 3 --width 320
python3 -I -B -W error verify.py --emit cells --order 3 --width 320
python3 -I -B -W error verify.py --emit curve --order 3
python3 -I -B -W error verify.py --emit comparisons
\end{verbatim}
\end{quote}
The module is \texttt{ascon\_d3\_k320}, with suffix \texttt{\_nangate45}
for the mapped netlist. Bit $320i+64w+b$ on \texttt{x} and \texttt{y}
denotes share $i$, word $w$, bit $b$. The \texttt{layout} function follows
Section~\ref{sec:seed}. The optional \texttt{--liberty} command reads the
pinned file~\cite{lib} on stdin and checks its digest, eight cell areas
and the absence of a native \texttt{DFFE\_X1}. The default run uses
embedded constants and test data; it does not run the external tools.

\subsection{Gate-level checks and their limits}\label{sec:gatechecks}
The external runs used the unmodified output of \texttt{verify.py --emit mapped}
at $K=320$. The input files and their SHA-256 digests were:
\begin{flushleft}\footnotesize\ttfamily
ascon\_d1\_k320\_nangate45.v\\
3fbc1dc8ab79325f502f6940a5cdffa1de9fe5761fb47836beb200c083abb00d\\
ascon\_d2\_k320\_nangate45.v\\
a9296278692158064e0948711bba217e80463ba90e851a220fc65fa003014305
\end{flushleft}

\paragraph{First-order statistical check.}
PROLEAD~\cite{prolead} compared fixed-zero and random groups using these settings:
\begin{flushleft}\small\ttfamily
analysis\_strategy=sca, order=1, notion=ps, variate=univariate,\\
transitional\_leakage=true, minimize\_probing\_sets=aggressive,\\
compact\_distributions=true, number\_of\_clock\_cycles=51.
\end{flushleft}
Only \texttt{rst} was high at harness cycle~0. Cycle~1 was core edge zero:
reset low, \texttt{start}=1, group shares 0 and 1 on \texttt{x[319:0]}
and \texttt{x[639:320]}, respectively, and a fresh independent uniform
725-bit \texttt{seed}. All external inputs were zero in cycles 2--51;
\texttt{p8} stayed low throughout. The 51-cycle window includes the hold
after \texttt{valid} at cycle~49.
\par\smallskip\noindent
\begin{minipage}{\linewidth}
\centering\small
The harness checked the exact zero-input result $\text{\ascon}(0)$ (hexadecimal, high bits first):\par
\footnotesize\ttfamily
045d648e4def12c93fe53f36f2c1178c6937f83e03d11a509b9bfb8513b560f778ea7ae5cfebb108
\end{minipage}

\begin{table}[!ht]
\centering\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrrl@{}}
\toprule
Cycles & Standard probes & Extended probes & Sets & Max. $-\log_{10}p$ & Result \\
\midrule
1--8   & 36,704 & 47,640 & 31,997 & 4.259494 & OKAY \\
9--17  & 41,292 & 59,550 & 41,139 & 4.440697 & OKAY \\
18--25 & 36,704 & 53,595 & 36,568 & 4.060259 & OKAY \\
26--34 & 41,292 & 59,550 & 41,139 & 4.437615 & OKAY \\
35--42 & 36,704 & 53,595 & 36,568 & 4.542120 & OKAY \\
43--51 & 41,292 & 59,550 & 41,139 & 4.893572 & OKAY \\
\bottomrule
\end{tabular*}
\caption{PROLEAD at $d=1$, $K=320$. Each shard used 327,680 traces,
about $9.5\times$ the required 34,577. Set counts are after minimization;
scores use uncorrected $p$-values.}
\label{tab:shards}
\end{table}

All six shards in Table~\ref{tab:shards} returned \texttt{OKAY}:
0 of 228,550 sets reached the threshold. The global uncorrected maximum was
$-\log_{10}(p)=4.893572<5.0$. This is statistical non-detection for
the tested univariate configuration, not a proof of joint trace security.

\paragraph{Bounded formal check.}
On the first-order netlist, CocoAlma~\cite{cocoalma} with CaDiCaL,
strict glitches and transient mode checked cycles 0--4 inclusive.
At cycle~4 the formula had 366,847 variables and 916,089 clauses.
The run returned ``The execution is secure'' in 283.40~s. In a negative
control, labeling the setup seed \texttt{unimportant} produced both a
stable and a transient leak at cycle~1 (\texttt{and d\_5936[0]}) in 2.76~s.
A separate 49-cycle run reported no leak through cycle~6 (998,625
variables and 2,399,333 clauses) and reached cycle~7 before cutoff.
There is no completed formal verdict beyond cycle~4.

\paragraph{Second-order diagnostic.}
PROLEAD processed 61,052 instances including 9,977 FFs and retained
9,960 probing sets. Only 64 of 45,014 required traces ran (maximum
$-\log_{10}(p)=3.197569$, \texttt{OKAY}). This tested bit-level function
and probe placement only; it provides no second-order statistical sign-off.
Neither tool was run at orders three through five. SILVER and MaskVerif
were not run. These checks neither extend the proof beyond the model in
Section~\ref{sec:contract} nor constitute physical silicon sign-off.

\subsection{Formalization}\label{sec:formalization}
The companion Lean~4 archive \texttt{AsconMasking48Clk.tar.gz} (Lean~4.35.0
and Mathlib revision \texttt{56a005855ea1}) formalizes all four numbered
statements in this paper under the universal entry point
\texttt{AsconMasking48Clk.main\_theorem}:
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Theorem~\ref{thm:main} (\texttt{AsconMasking48Clk.invocation}):
formalizes the independent masked execution (\texttt{execute}), proves
\texttt{TraceCorrect} against the native round equations
(\texttt{asconP12}, proved bijective), verifies the setup cardinality
$2^{\mathrm{setupBits}(d)}$, transpose tile advancement (\texttt{TileLaw})
and interface schedule (\texttt{ClockLaw}), and constructs the triangular
setup bijection (\texttt{coupling}) proving \texttt{ExactSimulation} for
fixed-location register-cut disclosures (\texttt{Location},
\texttt{request}, \texttt{History}) and output requests with $p+|O|\le d$.
\item Lemma~\ref{lem:rank} (\texttt{AsconMasking48Clk.binary\_rank}):
proved over \texttt{ZMod~2} for arbitrary finite time index sets via
roots of $z^7+z+1$ (order~127) and $z^9+z^4+1$ (order~511) in an
algebraic closure, Frobenius conjugates and a Vandermonde rank argument,
without taking a matrix certificate as input.
\item Lemma~\ref{lem:delete} (\texttt{AsconMasking48Clk.deletion}):
proves column linear independence after erasing arbitrary subsets of
coefficient positions (including the empty set) for orders
$d\in\{1,\ldots,5\}$ with $s+e\le d$, lifting a dependence through the
transformed initial basis columns (\texttt{initialBasis}).
\item Proposition~\ref{prop:entropy} (\texttt{AsconMasking48Clk.entropy}):
proved for arbitrary permutations of five 64-bit words, deterministic
output functions of fixed input shares and arbitrary finite private setup
laws (\texttt{FiniteDist}) satisfying the zero-internal-probe marginal
condition (\texttt{OutputSNI}), deriving \texttt{UniformSharing} and the
$320d$-bit base-two Shannon entropy lower bound.
\end{itemize}
\texttt{AsconMasking48Clk.nonvacuity} instantiates all four results across
all five protection orders $d\in\{1,\ldots,5\}$ and all five widths
$K\in\{320,160,80,40,18\}$, verifying the interval counts
$48,60,84,132,252$ and setup lengths $725,3199,6222,13394,20155$ with zero
online randomness (and testing single internal locations and single outputs
separately at order one).

The formalization is stated at the paper's register-cut and
sufficient-disclosure level for one legal invocation with finite setup
laws; any narrower physical view obtained by deterministic restriction
inherits the same coupling. No parser, synthesis pass, mapped cell graph,
pin ordering or emitted SystemVerilog/Nangate45 netlist is proved in Lean
to realize that observation alphabet. PROLEAD, CocoAlma, area and timing
estimates, empirical trials, unnumbered architecture bounds, countably
infinite or continuous entropy sources, mobile probes, analog effects, and
repeated setups or multiple invocations without reset lie outside the
formalized proof.

\section{Conclusion}
The width of the nonlinear mask generator sets the interval count without
changing the private entropy required at capture. With one tile per round
the circuit returns the registered shares in 48 clocks at all five orders.
With a 64-clock budget, halving the width to 160 gives the smallest
unbuffered cell inventory in this family. Both choices require a fresh seed for every
call. The proof accounts for observations inside the generator over the
whole call, even though its expanded masks need not all be independent.
Buffering and routing may change the observed cones. The resulting circuit
would need both timing analysis and renewed verification.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\medskip\noindent
The manuscript source and PDF are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The authors' original code in \texttt{verify.py} and authored files in
\texttt{AsconMasking48Clk.tar.gz} are licensed under MIT; third-party
material retains its own terms (see \texttt{LICENSE}).

\end{document}